\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Nm}{\operatorname{Norm}}

\newcommand{\calN}{\mathcal N}
\newcommand{\one}{\mathbf 1}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\title{The longest strict chain of primitive norm-degree spectra in split polynomial orders}
\author{Pengcheng Chen}\date{29 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Consider the polynomial order defined by
$1+\prod_{i=1}^d(X-a_i(S))$, where the centers are distinct complex
polynomials and at least one difference is nonconstant.
After a polynomial substitution $S=P(T)$ of degree at least two,
we exclude elements of the original order and require coprime
power-basis coordinates. We compare the resulting sets of norm
degrees. Starting with the binary layer, how
many times can the spectrum increase as we allow successive powers
of the generator? For fixed $d\ge3$ the maximum number of strict
inclusions is $\lceil d/3\rceil-1$, except in degree six where it
is two. If this maximum is $k$, the powers through exponent $k+1$
always give the full spectrum, and this bound is sharp.
In every degree, centers in
$\mathbb Z[S]$ and $P=T^3$ realize all the increases consecutively.
The upper bound combines interpolation, simultaneous firing of
bounded sets and an exhaustive finite verification included in the
source. The lower bounds use integer evaluation determinants and,
in degree six, the equality cases of a cut bound.
\end{abstract}
\noindent{\small \textit{2020 Mathematics Subject Classification.}
Primary 11D57. Secondary 11R58.}

\section{The extremal problem}
A binary form records what two coordinates can achieve. In a
polynomial order, adjoining the next power of the generator can
fill a gap among the attainable norm degrees. The order of
appearance need not follow the size of the degree. In a sextic
example below, degree $25$ first occurs with three coordinates,
whereas degree $21$ needs four. We ask how often a new power can
make a difference along a single chain.

Fix $d\ge3$, distinct $a_i\in\C[S]$ with at least one nonconstant
difference, and $P\in\C[T]$ of degree $m\ge2$. Set
\[
 f(S,X)=1+\prod_{i=1}^d(X-a_i),\quad
 S=P(T),\quad f(S,\beta)=0,\quad
 A_0=\C[S,\beta],\quad A=\C[T,\beta].
\]
We work in these orders throughout. An element of $A$ is
\emph{primitive} if its $d$ polynomial coordinates in the power
basis have gcd one, and \emph{new} if it is outside $A_0$.
For $1\le r\le d-1$ define
\[
 L_r=\calN_{r+1}=
 \left\{\deg_T\Nm_{\C(T,\beta)/\C(T)}u:
 u=\sum_{i=0}^r p_i(T)\beta^i,\ p_i\in\C[T],\
 u\text{ primitive and new}\right\}.
\]
Thus $r$ is the maximum allowed exponent, and $r+1$ counts
coordinates. For instance, the binary layer comes from the
norm $\prod_i(X-a_i(P(T))Y)+Y^d$ of $X-\beta Y$. The centers
and $P$ stay fixed along the chain. Write
\[
 s=\min\{r:L_r=L_{d-1}\},\qquad
 j=\#\{r:1\le r<d-1,\ L_r\subsetneq L_{r+1}\}.
\]
Then $j\le s-1$, since equality with the full spectrum persists
at every higher power. An equality between two intermediate
layers alone would not justify this conclusion.

\begin{theorem}\label{main}
Let
\[
 R=\lceil d/3\rceil,\qquad
 R_*=R+\begin{cases}1& d=6,\\0& d\ne6.\end{cases}
\]
For every configuration, $L_{R_*}=L_{d-1}$. Taking the maxima
over all admissible centers and all substitutions for fixed $d$,
\[
 \max s=R_*,\qquad \max j=R_*-1.
\]
Both maxima occur together. For each $d$ there are centers in $\Z[S]$
for which $P=T^3$ gives
\[
 L_r\subsetneq L_{r+1}\qquad (1\le r<R_*).
\]
Thus the largest possible number of coordinates in the first full
layer is $R_*+1$.
\end{theorem}

The comparison is by norm degree. It need not preserve the norm
polynomial or the unit orbit of a particular representative. In
degree three the chain has no strict steps. In degrees four and
five it has at most one. In degree six the one-moving-center
construction \eqref{integral} gives only one step under cubic
substitution, whereas three pairs of centers give two.

\paragraph{Context.}
Binary problems with a prescribed or bounded right side include
Ziegler's cubic problem \cite{Zi}, the quartic inequalities of
Fuchs and Jadrijevi\'c \cite{FJ}, and the quartic family in
\cite[Theorem 1.1]{FJP}. The latter has three constant centers
and one moving center. Height bounds for norm forms on
nondegenerate modules \cite[Corollary 1]{Gaal} address a different
quantifier from equality of the spectra of two nested modules.
The general assumptions on the centers already occur in
\cite[Section~2]{Chen}. We use the local argument of Lemma~2.1,
the exchange in the proof of Lemma~2.2 and the natural unit
vectors from Proposition~2.3. We do not require a description
of the entire unit group.

For attribution we cite related project manuscripts by title,
without assuming publication. The column and binary arguments
appear in \cite{Columns,Binary}, and the reduction by units in
\cite{OneVal}. The full power-basis study \cite{PB} includes a
test for prescribed vectors, redundancy of the last coordinate,
the spectrum with one moving center and long chains for quadratic
substitution. Here we seek a sharp cap valid for all centers and
all substitution degrees, with an integral construction attaining
it. The proof uses a contribution from a positive substitution
column in addition to the weight between firing blocks.

The related question in \cite{Stab} fixes the binary layer and asks
for the last substitution degree at which any increase can occur.
Its sextic obstruction consists of two triples at substitution
degree seventeen. Our extremal chain uses three pairs already at
degree three. Neither proof requires the main result of the other.

\paragraph{Structure of the proof.}
Sections~\ref{sec:base}--\ref{sec:check} give a computer-assisted
upper bound. Inequalities handle both unbounded ranges.
Section~\ref{sec:check} gives the finite algorithm. Its complete
Python implementation is embedded in this article's \LaTeX{}
source (Appendix~\ref{code}). The two lower bounds in
Sections~\ref{sec:cubic} and \ref{sec:six} are independent of
the computation.

\section{Branches, units and interpolation}\label{sec:base}
Write $v_i$ for the highest Laurent exponent at branch $i$,
in the parameter of the ring under discussion, with $v_i(0)=-\infty$.
Put $w_{ii}=0$, $w_{ij}=\deg_S(a_i-a_j)$ for $i\ne j$ and
\[
 W=mw,\quad K_i=\sum_j W_{ij},\quad K=\min_i K_i,\quad B=\sum_i K_i.
\]
For a matrix $D=w$ or $W$, write $D(i,J)=\sum_{j\in J}D_{ij}$.
The strong triangle inequality holds. Vertices at distance zero
form classes with identical rows, called zero classes. The graph
of positive edges is connected, so $K\ge m$.

At $a_i$ set $z=1/S$ and $X=a_i+z^{K_i/m}Y$. Reduction of $f$
at $z=0$ gives $1+cY$ with $c\ne0$. Lifting this simple root
gives a Laurent root $\beta_i$ with
$\deg_S(\beta_i-a_i)=-K_i/m$. The difference degrees of distinct
roots are $w_{ij}$. Substitution gives the same statements with
$W$ and $-K_i$ upstairs. In either polynomial ring $f$ is irreducible.
Indeed a proper nontrivial monic factor would select a subset of
the roots. Choose a vertex outside it incident to a positive edge
into it. Evaluating the factor at this center gives a polynomial of
positive degree dividing one, a contradiction. Here monic factors
over the fraction field descend by integrality.

In particular every element has a unique representative of
$X$-degree $<d$ in the power basis, and
\[
 u=\sum_{j=0}^{m-1}T^j A_j,\quad A_j\in A_0,\qquad
 b_i=v_i(u)=\max_j\{m v_i(A_j)+j\},\qquad N(u)=\sum_i b_i .
 \tag{1}\label{col}
\]
Here $N$ is the degree of the norm upstairs and $N_0$ will denote
its downstairs analogue. The column decomposition follows from
the free basis $1,T,\ldots,T^{m-1}$ over $\C[P]$ in $\C[T]$
by polynomial division. Indeed $P(T)^kT^j$ for $k\ge0$,
$0\le j<m$ have pairwise distinct leading degrees covering every
nonnegative integer. Distinct finite entries in a maximum
have distinct residues. We call $A_j$ a positive column if $j>0$.

As in the earlier binary arguments \cite{Columns,Binary}, a primitive new $u$ has at least two columns independent over
$\C(S)$. Otherwise divide a generator of the line of coordinate
vectors by its polynomial content. B\'ezout then makes every
column a polynomial multiple of the resulting primitive vector,
and primitivity upstairs makes the combined multiplier constant.
In particular $u$ has a nonzero positive column and is nonscalar.
Multiplication by an old order unit preserves primitivity and newness
by invertibility over $\C[S]$. It preserves $N$ as well.

For $U_i=\beta-a_i$ put $U_J=\prod_{i\in J} U_i$, allowing
multiplicities when specified. These are old units since the
product of all $U_i$ is $-1$. Their degree vectors upstairs
are sums of columns of the negative graph Laplacian, with
diagonal $-K_i$ and off-diagonal entries $W_{ij}$.
Downstairs divide by $m$.

\begin{lemma}\label{exchange}
Work over either parameter, with weight matrix $D$ as above.
If a nonzero reduced representative $H$ has $X$-degree $p<d$ and leading
coefficient of parameter degree $e$, there is a set $J$ of
size $p$ such that
\[
 v_i(H)\ge e+D(i,J)\qquad (i\notin J).
\]
Also $H$ can be multiplied by a product of integral powers of
the $U_i$ so that all its branch degrees are nonnegative.
This second assertion allows a change of representative degree.
\end{lemma}
\begin{proof}
Choose $F$ of size $p+1$ maximizing
$\sum_{i<j,\ i,j\in F}D_{ij}-\sum_{i\in F}v_i(H)$.
Interpolation gives
\[
 [X^p]H=\sum_{i\in F}H(\beta_i)
       \bigg/\prod_{j\in F\setminus\{i\}}(\beta_i-\beta_j).
\]
For some $i$ we have $v_i(H)-D(i,F)\ge e$.
Exchanging this $i$ with any outside vertex in the maximizing
inequality proves the assertion with $J=F\setminus\{i\}$.

For the reduction compare \cite{OneVal} and the graph divisor translations in \cite{BN}. Write $\Delta$ for the Laplacian. Among translates $v$ of the
degree vector by $\Delta\Z^d$, minimize
$\sum_i\max(0,-v_i)$. The minimizing vectors form a finite set
because the sum is fixed. If a minimum has $v_q<0$, take one
with that property minimizing $\sigma^t v$, where
$\Delta\sigma=\one-d e_q$ and $e_q$ is a coordinate vector.
Such a solution exists by connectivity. Start with $F=\{q\}$
and adjoin any outside $i$ with $v_i<D(i,F)$. If this stops with
$I=F^c$ nonempty, $v-\Delta\one_I$ is nonnegative on $I$
and does not decrease any entry on $F$. Either negative mass
decreases or $v_q$ stays negative and the linear functional
decreases by $|I|$. Both are impossible. We have an ordering in
which at each prefix $F$ every $i\in F$ satisfies $v_i<D(i,F)$.
For the representative of this translate, of degree say $p'$,
interpolation on the first $p'+1$ vertices would give a leading
coefficient of strictly negative degree. This contradiction
proves the claim.
\end{proof}

\begin{lemma}\label{make}
Fix $1\le r\le d-1$. Consider a finite list of $T^p U_J$, with $p\ge0$ and multisets
$|J|\le r$. Suppose some $p>0$ and some $J\ne\varnothing$,
possibly in different terms. A primitive new representative of $X$-degree at most $r$ realizes
the coordinatewise maximum of their degree vectors and zero.
Any nonnegative vector so realized, or realized by another
primitive new representative, can be increased by $\one$ repeatedly
within the same power bound.
\end{lemma}
\begin{proof}
For a term with $p>0$ also allow $T U_J$ in the combination.
It satisfies the required upper bounds and its monic unit factor
makes this term new, even when $T^p$ happens to be old.
Here $|J|<d$ ensures that no reduction of the monic polynomial
$U_J$ is needed. General complex coefficients avoid descent
and ensure a nonzero nonscalar coordinate. At each point of
positive prescribed degree the cancellation condition is a proper
hyperplane. Now add a free constant, avoiding cancellation at
degree zero and avoiding simultaneous coordinate vanishing at
the finitely many roots of the chosen nonscalar coordinate.
This proves the first assertion. For the second, use $Tu+c$ with
a general constant. Multiplication by $T$ cannot put $u$ into
$A_0$, since that would put all its columns on one $\C(S)$-line
by expanding $1/T$ over $\C(S)$. The same finite exclusions
give primitivity and the degrees all rise by one.
\end{proof}

\begin{lemma}\label{tail}
For any vertex $i$, $L_1$ contains all integers from
$K_i+(d-1)(d-2)$ onwards.
\end{lemma}
\begin{proof}
Choose $Y\notin\C[P]$ of degree $L\ge d-2$ and take
$X=[\beta_i Y]_++Z$, using the polynomial part upstairs and a
general polynomial $Z$ of degree $e$, $0\le e\le d-2$.
For $Y$ one may take $T^L+\lambda T$ for general $\lambda$,
as $T\notin\C[P]$.
The error $X-\beta Y$ has degree $e$ at $i$ and $L+W_{ij}$
at each $j\ne i$. Avoid finitely many leading cancellations
and $X=0$ at roots of $Y$ simultaneously. These exclude
only finitely many proper affine subspaces, even for $e=0$. This gives
$K_i+(d-1)L+e$, covering the stated tail.
\end{proof}

\section{The cost of a missing degree}\label{sec:upper}
Fix a power bound $r$ with $1\le r\le d-2$ and put
$h=r+1$, $\ell=d-h$. Assume for this section that
$n\in L_{d-1}\setminus L_r$. For a partition $\mathcal F$ into
nonempty blocks of size at most $\ell$ let $C(\mathcal F)$ be
the sum of weights over unordered pairs in different blocks. Define
\[
 \eta(F)=\min\left\{|F|,\,1+\min_{i\in F}W(i,F)\right\}.
\]
\begin{proposition}\label{fire}
There is such a partition with
\[
 n\ \ge\ C(\mathcal F)+\min_{F\in\mathcal F}\eta(F).
 \tag{2}\label{marked}
\]
\end{proposition}
\begin{proof}
Start with a nonnegative degree vector of a full representative
by Lemma~\ref{exchange}. A nonempty set $F$ of at most $\ell$
vertices may fire if $b_i\ge W(i,F^c)$ on $F$. Multiplying by
$U_F$ subtracts this amount there and adds $W(i,F)$ elsewhere.
Every new representative still has $X$-degree $p\ge h$.
Lemma~\ref{exchange} supplies $J$ of size $p$ whose complement
can fire. Indeed it has between one and $d-h$ vertices and
every member has at least the weight of its edges into $J$.
Thus the process continues indefinitely. A vertex fires
infinitely often, and so does each of its positive neighbors,
since otherwise the latter would receive unbounded weight after
their last firing. Connectivity proves this for every vertex.

Stop a finite segment when all vertices have fired at least once.
Group vertices by their last firing, most recent first. At the
end of the segment each $b_i$ is at least the weight $x_i$ from
$i$ to all earlier blocks in this list, received after its own
last firing. Thus $\sum x_i=C(\mathcal F)$.
The last-firing method for single vertices occurs, for instance,
in \cite{BLS,KT}. For simultaneous firing compare \cite{CPS,Backman}. The vector
$x$ is related to the divisor following Definition~2.1 in
\cite{MSW}. To compare the conventions, orient the interblock
edges toward earlier blocks. Disconnected blocks can be separated
into their connected components without changing $x$. We keep
the original blocks when computing the charge below.

Apply the downstairs exchange assertion to any nonzero positive
column of the final representative, obtaining a set $J$ of its
$X$-degree, possibly empty. By \eqref{col},
$b_i\ge 1+W(i,J)$ outside $J$. Let $F$ be the first block not
contained in $J$ and put $A'=F\setminus J$. Then
\[
 \sum_{i\in A'}(b_i-x_i)\ge |A'|+
                \sum_{i\in A'}W(i,F\cap J).
\]
If $A'=F$, this suffices. Otherwise the internal cut is at least
the minimum row sum on $F$. Indeed this holds on any induced
subgraph. For positive diameter $D$, partition it by distance
$<D$. On one side $H$ of the cut every vertex sees a $D$-edge
across the cut. If a side lies in a single class take that side,
and otherwise either side works. For $i\in H$ the cut minus
the row sum at $i$ is
$\sum_{k\in H\setminus\{i\}}(W(k,F\setminus H)-W_{ki})\ge0$.
Diameter zero is immediate. In particular the minimum of
$|A'|+\sum_{i\in A'}W(i,F\setminus A')$ over nonempty $A'\subseteq F$
is exactly $\eta(F)$. The full set and a singleton of minimum
internal row sum realize the two candidates. Since $b_i-x_i\ge0$
everywhere, this gives \eqref{marked}.
\end{proof}

In degree three use $r=1$. All blocks are singletons, so $n>B/2$.
As $B/2\ge3K/2>K$ and $B/2,K$ are multiples of $m$, this contradicts
Lemma~\ref{tail}. For the rest of the upper bound we may assume $d\ge4$.

\begin{lemma}\label{global}
Let $t$ be the size of the zero class of a vertex of cost $K$.
For any partition as above, writing $C=C(\mathcal F)$, we have
\[
 B\ge\max(d,2t)K,\qquad C\ge\max\{hB/(2d),(t-\ell+1)K\}.
\]
When $2h\le d$ we also have
\[
 C\ge h(1-2h/d)K+h^2 B/d^2 .
\]
\end{lemma}
\begin{proof}
The zero class contributes $tK$ across its cut. Each outside
vertex sees at least $t-\ell+1$ members of the class outside
its own block, all at the same distance from it. This proves
the bounds involving $t$.

The matrix $W$ is nonpositive on the zero-sum subspace. Indeed
it is a sum of threshold matrices $\one_{\{W_{ij}\ge q\}}$,
$q=1,\ldots,\max W_{ij}$. Each is the adjacency matrix of a
complete multipartite graph and has quadratic form minus the
sum of squared part sums on that subspace. This is the negative
type property, cf.\ \cite[Corollary 5.3]{Faver} after identifying zero classes. The block summation below also follows from \cite[Lemma 6]{Cev}. Applying it to
$\one_A-(a/d)\one$, $a=|A|$, gives
\[
 I_A:=\one_A^t W\one_A\le (2a/d)K_A-(a/d)^2B,
 \qquad K_A=\sum_{i\in A}K_i.
\]
Sum $I_F/|F|$ over blocks to get at most $B/d$.
Thus $2C=B-\sum I_F\ge (1-\ell/d)B$.

If $2h\le d$ and a block has size at least $h$, take the smaller
side $A$ of its cut. Then $h\le a\le d/2$ and
\[
 C\ge K_A-I_A\ge g(a)=a(1-2a/d)K+(a/d)^2 B .
\]
Since $B\ge dK$, $g'(a)\ge(1-2a/d)K\ge0$. If every block is
smaller than $h$, replace $\ell$ by $h-1$ in the preceding
summation to get $C\ge B/4=g(d/2)\ge g(h)$.
\end{proof}

\begin{example}\label{failed}
A tempting stronger estimate would replace $hB/(2d)$ by
$pB/d^2$, with $p$ the number of crossing pairs. For $d=15$,
$m=2$, centers $0,1,\ldots,13,S^7$ and $r=5$, take a block
$J$ containing the moving vertex and eight constants. The
partition into $J$ and $J^c$ has $C=84$, $B=392$, $p=54$.
The element $T+U_J$ has degree one on $J$ and fourteen off it.
Firing $J^c$ and then $J$ restores its vector. Even its norm
degree $93$ is below $pB/d^2=94.08$. This refutes the estimate
for recurrent firing. The degree itself is attainable at cap
five by the next lemma.
\end{example}

\section{Intervals in the smaller module}\label{sec:interval}
Hereafter all intervals are integral. For integers $x,b$ with
$b\ge0$ write $x-[0,b]=[x-b,x]$.

\begin{lemma}\label{interval}
The following intervals and their translates by $d\Z_{\ge0}$
are contained in $L_r$.
\begin{enumerate}
\item For distinct vertices $J$ with $1\le |J|\le r$ and $L\ge1$,
\[
 \sum_{i\in J}K_i+dL-
     \left[0,\sum_{i\in J}\min(K_i,L)\right].
 \tag{3}\label{distinct}
\]
\item Fix a zero class of size $t$, with common row sum $y$.
Let $w'>0$ be an integral lower bound for all its external
distances upstairs. For $1\le j\le r$, $L,s\ge0$, $L+s>0$,
$s\le jw'$, set $q=\min(t,j-\lceil s/w'\rceil)$. Then we have
\[
 j y+dL+t s-[0,q\min(y,L+s)].
 \tag{4}\label{single}
\]
\end{enumerate}
\end{lemma}
\begin{proof}
For \eqref{distinct} use $T^L U_J$ and
$T^{L-\delta_i}U_{J\setminus\{i\}}$ for all $i\in J$, with
$0\le\delta_i\le\min(K_i,L)$. At $i$ the maximum equals
$L+W(i,J)-\delta_i$, taking $\delta_i=0$ off $J$.
Indeed the other terms at a marked vertex retain its factor
and lose at least $K_i$ relative to $L+W(i,J)$.
Apply Lemma~\ref{make} and sum.

For \eqref{single} mark a subset $Q$ of $q$ vertices in the
class. Take a multiset $M$ of size $j$ in the class containing
$Q$. Use
\[
 T^L U_M,\qquad T^{L+s}U_Q,\qquad
 T^{L+s-\delta_i}U_{Q\setminus\{i\}}\quad (i\in Q),
 \qquad 0\le\delta_i\le\min(y,L+s).
\]
At an outside vertex of distance $v$ from the class the maximum
is $L+jv$ since $(j-q)v\ge s$. Within the class it is $L+s$
at unmarked vertices and $L+s-\delta_i$ at marked ones.
The first term there has degree at most $L-y$ at a marked
vertex. Lemma~\ref{make} applies also for $q=0$.
The independent deficits in either construction give all
integers in the stated interval.
\end{proof}

For Example~\ref{failed} use $j=5,L=0,s=2,w'=14$ to get
$[90,98]$. More generally take the $j$ cheapest vertices in
\eqref{distinct}, with $L=\lceil(d-1)/j\rceil\le K$.
Their combined cost $v$ is at most $jB/d$. We obtain at least
$d$ consecutive integers ending at $v+dL$, hence every integer
greater than $v+d(L-1)$. In particular the following suffices
to rule out a missing degree, by Proposition~\ref{fire} and
Lemma~\ref{global}.
\[
 1\le j\le r,\quad L=\lceil(d-1)/j\rceil\le K,\qquad
 (h-2j)B\ge 2d^2(L-1).
 \tag{5}\label{avg}
\]

\section{One moving center and the unbounded ranges}\label{sec:star}
Suppose the zero classes have sizes $d-1$ and one. Translate
the generator by a center of the large class. This preserves the
filtration, primitivity and newness, as the change of coordinates
is invertible over the old ring. The centers now have the form
$c_1,\ldots,c_{d-1},Q(S)$ with distinct constants $c_i$.
Write $S'=Q(P(T))$, of degree $K$, and $x$ for the new generator.
We may use the smaller old ring $\C[S',x]$ for necessary
conditions, since every new element remains new relative to
this ring. When $K=2,3$, necessarily $m=K$ and $Q$ is linear,
so the two old rings coincide. In fact these values of $K$
already force such a configuration, since a minimum row has
exactly one positive entry.

\begin{lemma}\label{star}
In this configuration every full degree lies in
\[
 \{Ka:a\ge d\}\ \cup\
 \bigcup_{a\ge1,\ 1\le z<K}
       [Ka+\max(1,d-a)z,Ka+dz].
 \tag{6}\label{necessary}
\]
All indices are integral. For $K=2,3$ the cap $R=\lceil d/3\rceil$
gives the full spectrum $[d+K-1,\infty)$.
\end{lemma}
\begin{proof}
With $G(X)=\prod_{i<d}(X-c_i)$ we have
$S'=x+1/G(x)$, hence $\C[S',x]=\C[x,1/G(x)]$.
The $d$ simple poles of $S'$ are $\Omega=\{c_i:i<d\}\cup\{\infty\}$.
Downstairs Laurent degree is pole order at these points,
allowing negative values. Expand the element in columns for
$S'$ and write their evaluations as
\[
 A_j(x+1/G(x),x)=H(x)p_j(x),\quad
 p_j\in\C[X],\quad\gcd_j p_j=1,\quad D=\max_j\deg p_j .
\]
This follows by clearing denominators and extracting the polynomial
gcd. Column independence implies $D\ge1$. Off $\Omega$, $H$ has
no poles. Let $C$ count its zeros there with multiplicities.
For $b_i'=\max_j v_i(A_j)$ put
$\rho_i=\max\{j:v_i(A_j)=b_i'\}$. At finite marked points at
least one $p_j$ is nonzero, and the maximum pole order at infinity
among them is $D$. Summing the orders of $H$ on the projective
line therefore gives
\[
 a=\sum_i b_i'=D+C,\qquad n=Ka+\sum_i\rho_i.
\]
If $t$ is the largest nonzero column index, then $1\le t<K$.
Whenever $\rho_i<t$, the degree-$D$ homogenization of $p_t$
vanishes at $i$, including the possible zero at infinity. Thus
\[
 n=Ka+dt-u,\qquad 0\le u\le t\min(D,d).
 \tag{7}\label{loss}
\]
If $z=\max_i\rho_i>0$, apply the same zero count to $p_z$ to
obtain \eqref{necessary}. If $z=0$, all $d$ points are zeros
of the homogenization of $p_t$, so $a\ge D\ge d$.
In particular $n\ge dt+(K-t)D+KC\ge d+K-1$.

For $K=2,3$ and $1\le j\le R$, take $1+T q(x)$ with $q$
monic of degree $j$ vanishing at exactly $b$ constant centers,
$0\le b\le j$. It is primitive by its constant and highest
coordinates and new by the latter. It has degree zero at these
$b$ points, one at the other constants, and $Kj+1$ at infinity.
This gives $[d+(K-1)j,d+Kj]$. For $K=3$ the intervals run
without gaps from $d+2$ through at least $2d$, and
$1+T^2(x-c_1)$ gives $2d+1$. For $K=2$ they cover
$[d+1,d+2R]$. Also $T+U_J$ with the moving vertex and $j-1$
constants in $J$ gives $2d-j$. Finally $x+\lambda T^2+T$
gives $2d$ for general nonzero $\lambda$.
Avoid both cancellation at infinity and the at most one choice
with $\lambda T^2+T\in\C[S']$. As $3R\ge d$,
there is no gap. All vectors are nonnegative, so
Lemma~\ref{make} completes the proof.
\end{proof}

\begin{proposition}\label{range}
For the upper bound of Theorem~\ref{main} it suffices to check
$4\le d<600$ and $4\le K<160$.
\end{proposition}
\begin{proof}
A failure at $R_*$ implies a failure at $r=R$, even when $d=6$.
Use $h=R+1$ and $\ell=d-h$. Degree three and $K\le3$ have
already been handled. For $K\ge160$ take
$j=\lceil d/12\rceil=\lceil R/4\rceil$. Then $L\le12$ and
$h/2-j\ge(R-1)/4$. For $R\ge6$ we have
\[
 (h/2-j)K\ge40(R-1)\ge33R\ge d(L-1).
\]
For $R=2,3,4,5$ the left hand side is at least $80,160,240,160$,
respectively, and the right hand side is at most $24,63,120,90$.
Thus \eqref{avg} holds since $B\ge dK$.

For $d\ge600$ and $4\le K\le159$ the minimum row has a zero
class of size $t\ge d-K/2\ge R\ge K-1$. Apply \eqref{single}
with $L=1$, $s=0$ and $K-1\le j\le R$. The intervals
$[d+j(K-1),d+jK]$ join to cover $[d+(K-1)^2,d+RK]$.
We have
\[
 RK-(K-1)^2\ge d-1,\qquad
 \frac{hB}{2d}\ge \frac{K(d-K/2)}{3}\ge d+(K-1)^2-1.
\]
For both numerical inequalities use $R\ge d/3$, then note
that the differences are increasing in $d$ and concave in $K$,
so it suffices to substitute $d=600$ and $K=4,159$.
The middle bound uses $B\ge2tK$. Thus the interval and its
translates cover every possible missing degree.
\end{proof}

\section{Finite verification of the upper bound}\label{sec:check}
We give the reduction and the full enumeration rules. The
supplement \texttt{verify\_extremum.py} implements them using
only Python integers and the standard library. Run
\texttt{python -B verify\_extremum.py} with assertions enabled.
This section is a computer-assisted part of the proof.
A failure at cap three in degree six implies failure at cap two.
Thus the preliminary exclusions at $r=R$ are safe also in this
degree. The final partition test must use the actual cap $R_*$.

\paragraph{Maintaining attainable integers.}
Use $r=R$ for the preliminary tests. For each residue $i$ modulo
$d$, maintain a number $f_i\equiv i$ such that $f_i+d\Z_{\ge0}$
is certified in $L_r$. Initialize with the first such numbers
in the binary tail of Lemma~\ref{tail}. Insert a certified
interval by taking minima, using its right endpoint and deficits
from zero through at most $d-1$. Omitting larger deficits can
only weaken this test. For \eqref{single}, loop over $1\le j\le r$,
$0\le s\le jw'$ and $0\le L\le d$ with $L+s>0$.
For fixed $j,s$ keep only the first admissible $L$ for each
individual deficit. Reusing that same deficit at a later $L$
adds a multiple of $d$. Larger $L$ can still introduce new deficits.
One may stop when the width reaches $d-1$, $L+s\ge y$ or $q=0$.
The function \texttt{same} also accepts $w'=0$ as a request for
$s=0$ alone, with $q=\min(t,j)$.

Write $b(d,K,t,B)$ for the maximum of the floors of the lower
bounds for $C$ in Lemma~\ref{global}, including the last bound
only when $2h\le d$. The positive charge in \eqref{marked}
makes the lower inequality in \eqref{window} strict. A lower estimate for $B$ can be used
throughout this test. In \eqref{avg} a successful test always has
$h>2j$ since $d\ge4$ and $L\ge2$. Any missing $n$ satisfies
\[
 b(d,K,t,B)<n\le f_{n\bmod d}-d .
 \tag{8}\label{window}
\]

\paragraph{Minimum row and radial distances.}
The following loops together with the last tests below are
exhaustive for a possible failure.
\begin{enumerate}
\item Loop over $4\le d\le599$ and $4\le K\le159$, performing
a redundant test of \eqref{avg} at $K=160$, $B=160d$.
Loop over $t_0=\max(1,d-\lfloor K/2\rfloor)\le t<d$.
There must be a divisor $m\ge2$ of $K$ with $m(d-t)\le K$.
Use $B\ge\max(d,2t)K$, \eqref{avg}, and \eqref{single} on the
minimum class with $w'=2$, or $w'=K$ when $t=d-1$.
Discard if \eqref{window} is empty for every residue.

The shortcuts in \texttt{pairs0} use these same tests. One may
replace $t$ by $t_0$ in lower bounds. If $t\ge r$, the $s=0$
table for this class is independent of $t$. The joined intervals
in Proposition~\ref{range} apply whenever $t\ge r\ge K-1$
and the displayed length and coverage tests there hold with
$b$ as the lower bound. Also, for $j\le r\le t$ the cost of
$j$ vertices is exactly $jK$ in this class. Thus for
$L=\lceil(d-1)/j\rceil\le K$, the test
$jK+d(L-1)\le b$ suffices.

\item For each allowed $m$, choose a vertex in this class as
origin. Its positive distances in units of $m$ form a partition
of $K/m$ into $d-t$ positive parts. Enumerate these in
nondecreasing order. Group the vertices of equal distance $w$
from the origin, restoring the factor $m$ and including the
zero group. Distinct groups have mutual distance the larger
radius. Record each group by $(w,u,x)$, where $u$ is its size
and $x=\sum_{w'\ne w}\max(w,w')u_{w'}$ is the external
contribution to each row. Use $B\ge\sum u\max(K,x)$, retest
\eqref{avg} and \eqref{window}, and update the minimum class
table with the actual smallest positive radius. Add the tables
of any singleton groups of positive radius using $y=x$ and
$w'=m$. Enumerate the remaining targets $f_i-d,f_i-2d,\ldots$
strictly above $b$.

\item For each positive group $(w,u,x)$ a possible row has
zero class size $1\le t'\le u$ and cost a multiple $y$ of $m$
with
\[
 \max(K,x+m(u-t'))\le y\le x+w(u-t').
\]
Discard row options certifying $n$ by \eqref{single}, with
$w'=w$ if $t'=u$ and $w'=m$ otherwise, or by the binary tail
at cost $y$. Every group must retain an option. The options need not all be compatible with one another.
Retaining extra possibilities here is safe. Sort the row
lower and upper estimates separately, repeating the minimum
and maximum surviving costs $u$ times in each group and using
$t$ copies of $K$ for the zero group. Sorting preserves the coordinatewise bounds
on the order statistics. The sum of the lower list bounds $B$
below. For each $j\le r$ the cost of the
$j$ cheapest vertices is a multiple of $m$ between the
corresponding prefix sums. If for some $j$ every such $v$
satisfies
\[
 L=\lceil(n-v)/d\rceil\ge1,\qquad v+dL-n\le j\min(K,L),
\]
discard by \eqref{distinct}.

\item Complete each positive group by all ultrametrics with
zero classes allowed and distances in units of $m$ from zero
through $k=w/m$, \emph{including} $k$. For $k=0$ or $u=1$
use the zero matrix. Otherwise partition $u$ into block sizes,
recurse with $k-1$ inside each block and put $k$ between
blocks. Sort equal-size children lexicographically.
This is exhaustive up to relabeling by taking the classes of
distance $<k$, allowing a single class. Recheck row costs,
zero classes and minimum positive distances, discarding a
completion that violates minimality of $K$ or certifies the
target. Combine the groups and use the actual $B$ and the
$j$ cheapest vertices in \eqref{distinct} for $1\le L\le d$.
\end{enumerate}

\paragraph{Final tests.}
For $d=6$ now use $r=3$, $\ell=2$ for constructions and
partitions. In other degrees keep $r=R$. Apply in order
the following three tests to each surviving $(d,n,m,W)$.
\begin{enumerate}
\item If the zero classes have sizes $d-1,1$, discard degrees
outside \eqref{necessary}.
\item Form vectors from Lemma~\ref{make} using one or two
terms $T^p U_J$ with $0\le p\le\lfloor n/d\rfloor$ and
$0\le |J|\le\min(3,r)$ drawn with repetition from the first
four and last four vertices. Require a positive exponent and
a nonempty multiset among the terms. Discard if the sum of
the coordinatewise maximum including zero is at most $n$
and congruent to $n$ modulo $d$. A failed search makes no
exclusion.
\item Compute the minimum right hand side of \eqref{marked}
over all partitions with blocks of size at most $\ell$.
Write $I(F)=\sum_{i<j,\ i,j\in F}W_{ij}$. On a remaining
multiset $A$ of identical-row types maximize the internal
weight, either without a mark ($M_0$), or with one block
marked and charged its $\eta$ ($M_1$). With $A'=A\setminus F$,
\[
 \begin{aligned}
 M_0(A)&=\max_F\big(I(F)+M_0(A')\big),\\
 M_1(A)&=\max_F\big(I(F)+\max(M_1(A'),M_0(A')-\eta(F))\big).
 \end{aligned}
\]
Take all blocks containing a fixed remaining vertex.
The empty values are zero and $-\infty$, respectively
(the code uses $-10^9$, smaller than any feasible marked
value even after adding all internal weights, as $d\le599$
and $W_{ij}\le K\le159$ by the radial description).
Symmetry within zero classes justifies the multiplicity states.
At the full multiset the desired minimum is $B/2-M_1$.
Discard if it strictly exceeds $n$.
\end{enumerate}

\begin{center}
\begin{tabular}{lr}
\hline
Stage & Records\\
\hline
Triples $(d,K,t)$ after initial tests & 470\\
Radial profiles with target & 18\,303\\
After row and cost tests & 257\\
Completed matrices with target and $m$ & 245\\
\hline
Removed by \eqref{necessary} & 38\\
Removed by explicit constructions & 141\\
Removed by \eqref{marked} & 66\\
Unresolved & 0\\
\hline
\end{tabular}
\end{center}

The counts refer to records of the indicated loops. In particular
a profile can have several targets, and a matrix can occur with
different substitution degrees. The largest surviving $d$ in the
first row is $63$, an output of the loop through $599$.

For a boundary example, take two zero classes of size three and
cross weight six, $n=37$. The last test has $\ell=2$.
The total weight is $54$ and at most three positive pairs can
be internal. Hiding three requires three mixed pairs, each
with charge two, giving $36+2=38$. Hiding fewer leaves at
least $42$ crossing. The strict bound $n>C$ alone would not
exclude this target. The enumeration proves the upper bound
in Theorem~\ref{main}. A separate export, \texttt{last\_records.py},
shares the preliminary enumeration and recomputes the last three
tests by choosing the marked block first and minimizing its
charge directly over nonempty subsets. This comparison alone
does not check the preliminary enumeration.

For a separate check, the accompanying package also implements
the four preliminary stages by inverting the deficit inequalities
and extending ultrametrics one vertex at a time. If $i$ is an old
vertex nearest to a new one at distance $z$, its new distance to
any old vertex $j$ is $\max(z,W_{ij})$. This follows from the
strong triangle inequality and minimality of $z$, including ties.
Comparison uses the tree of distance classes, with multiplicities.
The partition certificates for $d\le9$ can be checked by enumerating
all labelled partitions.

The only partition exclusion with $d>9$ has $d=30$, $n=211$
and two classes of size fifteen at distance two upstairs.
Here $\ell=19$. For an independent check, put
$H(t)=2\lfloor t^2/4\rfloor$. A block of size $t$ hides at most
$H(t)$ edge weight. As the successive differences of $H$ are
nondecreasing, $u$ remaining vertices hide at most
$H(\min(u,19))+H(\max(0,u-19))$. For a marked block containing
$a,b$ vertices of the two classes put $u=30-a-b$. The minimum of
\[
 450-2ab-H(\min(u,19))-H(\max(0,u-19))+\min(a+b,1+2\min(a,b))
\]
for $0\le a,b\le15$, $1\le a+b\le19$, is $221$ by direct substitution.
The blocks $(1,0),(9,10),(5,5)$ attain it, with the first marked.

\section{An integral construction in every degree}\label{sec:cubic}
For $I=\{1,\ldots,d-1\}$ choose mutually distinct primes $p_E$,
one for each $E\subseteq I$ with $|E|\le R-1$, including
the empty set. Take the centers $c_1,\ldots,c_{d-1},S$ with
\[
 c_i=\prod_E p_E^{\lambda(i,E)},\qquad
 \lambda(i,E)=\begin{cases}d&i\in E,\\ i&i\notin E.\end{cases}
 \tag{9}\label{integral}
\]
They are distinct by the prime for the empty set. Only existence
and an explicit prescription are intended here. These integers
can be large.

\begin{lemma}\label{dichotomy}
With these centers and any $m\ge2$, use the notation of
Lemma~\ref{star}, now with $S'=S$ and $K=m$. If a primitive new representative
has $X$-degree at most $r\le R$, then
\[
                  a\le r\quad\text{or}\quad a\ge d-r .
\]
\end{lemma}
\begin{proof}
Suppose $r<a<d-r$. Write the columns as polynomials $A_j(S,X)$
of $X$-degree at most $r$. Each $A_i p_j-A_j p_i$ vanishes at
$x$ and has $X$-degree at most $r+D\le r+a<d$. Irreducibility
over $\C(S)$ therefore makes all these polynomial identities.
Choose $b_j(X)$ with $\sum_j b_jp_j=1$. Then
$F=\sum_j b_jA_j\in\C[S,X]$ satisfies $A_j=Fp_j$ for every $j$. Then
\[
 H(x)=F(x+1/G(x),x),\qquad
 k=\deg_X F\le r-D,\quad C=a-D>k,\quad C+k\le d-3 .
\]
Indeed a column with $\deg p_j=D$ bounds $k$, and
$C+k\le a+r-2D\le d-3$ since $D\ge1$.
Let $b=\deg_S F$, $B_0(X)=[S^b]F$ and
$J(X)=G(X)^b F(X+1/G(X),X)$. This is a nonzero polynomial
and $J(c_i)=B_0(c_i)$ for all $i$. Let $E$ consist of the
indices with $J(c_i)=0$. Then $U=\prod_{i\in E}(X-c_i)$
divides $B_0$, so $e=|E|\le k\le R-1$.
Factor $J=h_0 U Q$, where $h_0$ has degree $C$ and
$Q=\prod_{i\in E}(X-c_i)^{z_i}$ with $z_i\ge0$. Indeed the
zeros away from the marked points are exactly those counted
in $C$. Putting $k'=k-e$ gives
\[
 h_0(c_i)Q(c_i)=(B_0/U)(c_i)\quad(i\notin E),\qquad
 \deg(B_0/U)\le k',\quad d-1-e\ge C+k'+2.
\]
If $q=\deg Q\le k'$, the difference is nonzero of degree
$C+q$ since $C>k$. It has too many roots.

If $q>k'$, choose any $C+k'+2$ remaining points in increasing
index order and evaluate the following list on them.
\[
 1,X,\ldots,X^{k'},\ Q,XQ,\ldots,X^C Q.
\]
The resulting square integer matrix has nonzero determinant.
In fact $\operatorname{ord}_{p_E}c_i=i$ for $i\notin E$
and $\operatorname{ord}_{p_E}(c_i-c_j)=i$ for $j\in E$.
Thus the row of entry valuations at $i$ is $i$ times
$(0,1,\ldots,k',q,\ldots,q+C)$, a strictly increasing list.
In the determinant the reversing permutation uniquely minimizes
the sum of valuations, since swapping any increasing pair of
assigned slopes decreases it strictly. This term cannot cancel.
The determinant is therefore nonzero over $\C$ as well, contradicting
the displayed relation. This use of a unique extremal permutation
is standard in tropical determinant arguments, cf.\ \cite{GN}.
Only integers were subjected to a valuation.
\end{proof}

\begin{example}
The column condition in Lemma~\ref{dichotomy} matters.
For $d\ge4$ take $c$ the largest constant in \eqref{integral},
$g(X)=(X-c)/G(X)$, and
\[
                  A=(S-c-g'(c))(X-c)-g(c).
\]
This is a primitive old representative. On the $x$-line it equals
$(x-c)^2-g'(c)(x-c)+g(x)-g(c)$ and has a double zero at $c$,
since $1+g''(c)/2>0$ by differentiating the product of
positive reciprocal factors there. It has simple poles at the other
$d-2$ constants and a double pole at infinity. Thus $D=0$
and $a=d-2$ lies strictly between $1$ and $d-1$. The same
holds for the new but imprimitive $TA$. The conclusion with
$r=1$ fails if either hypothesis is dropped.
\end{example}

\begin{proposition}\label{first}
Use \eqref{integral} and $S=T^3$. For every $1\le r<d$,
\[
        L_r\cap(-\infty,2d]=[d+2,\min(d+3r,2d)].
\]
The first full cap is $R$, and each step up to it is strict.
\end{proposition}
\begin{proof}
The constructions of Lemma~\ref{star} give the inclusion from
right to left and settle $r\ge R$. For $r<R$ and $n\le2d$,
\eqref{loss} rules out $t=2$ since it would give
$n\ge2d+D+3C$. Thus $t=1$ and $n\ge d+2a$.
We have $a\le d/2$ and $r<d/3$, so Lemma~\ref{dichotomy}
gives $a\le r$. Consequently $n\le d+3r$.
For the next step take $1+Tq(x)$ with
$q(X)=(X-c_1)(X-c_2)X^{r-1}$. All the $c_i$ are nonzero, so
exactly two constant centers are roots. Its norm degree is
$d+3(r+1)-2=d+3r+1\le2d$.
\end{proof}

\section{The extra step in degree six}\label{sec:six}
Here take $S=T^m$ and the ordered centers
\[
                     0,1,S,S+1,2S,2S+1 .
\]
The downstairs graph has three pairs, weight zero within each
pair and one between pairs. Every row sum is four.

\begin{proposition}\label{six}
For each $m\in\{3,5\}$ we have both strict steps with these centers,
\[
           7m+4\in L_2\setminus L_1,\qquad
           6m+3\in L_3\setminus L_2 .
\]
\end{proposition}
\begin{proof}
The two elements
\[
               U_5+T U_2U_6,\qquad T+U_1U_3U_5
\]
have respective degree vectors
\[
 (m+1,m,2m+1,2m+1,m+1,0),\qquad
 (1,2m,1,2m,1,2m).
\]
In the first vector, at vertex six the first term has degree zero
because vertices five and six form a pair. The quadratic
coefficient of the first element is $T$, and at $T=0$ its
linear coefficient is one. The second element is monic in the
generator. Both are primitive and new.

\paragraph{Binary exclusion.}
Let $X-\beta Y$ be primitive and new, $L=\deg_T Y\ge0$ and $e$
the minimum of its six error degrees, taken at $i$. At any other
vertex $k$ the degree is $\max(e,L+mw_{ik})$ because at equality
a decrease would contradict minimality. Hence
\[
 n=e+\max(e,L)+4\max(e,L+m).
\]
Write $X_j,Y_j$ for the columns of $X,Y$. Choose $j\ne k$ with
$X_jY_k-X_kY_j\ne0$. Subtracting $\beta_i$ times the second row
from the first and using \eqref{col} gives
\[
 0\le m\deg_S(X_jY_k-X_kY_j)\le e+L-j-k .
\]
Thus $e+L\ge1$. If $e<0$, then $L\ge4m$, since otherwise
$X-a_iY$ is a polynomial of negative degree, forcing proportional
columns. In that case $n\ge20m+1$. If $e\ge L$ then $n$ is even.
In the remaining case $n-4m\in[5L,6L]$. The two desired
odd values have remainders $13,9$ for $m=3$ and $19,13$
for $m=5$, all outside these intervals for integral $L$.
Neither value is binary. The restriction on $m$ matters for
these witnesses. At $m=8$ the first target $60$ is already
attained by $T^3+1-\beta T^5$. The coordinates are coprime and
new, and the error at the zero center has degree three.
The other five errors have degrees $5,13,13,13,13$.

\paragraph{Quadratic exclusion with small column sum.}
Suppose a primitive new element of $X$-degree at most two
has columns $A_j$. Set
\[
 b_i'=\max_j v_i(A_j),\quad b=\sum_i b_i',\quad
 \rho_i=\max\{j:v_i(A_j)=b_i'\}.
\]
Thus $n=mb+\sum_i\rho_i$. We claim that if $b\le6$, then
$n$ is even or is in $L_1$.

A general complex linear combination of the columns attains
all the maxima simultaneously by avoiding finitely many proper
hyperplanes. Apply the nonnegative translation of Lemma~\ref{exchange}
to it and multiply every column by that same old unit. This
translates their maxima to nonnegative values with sum $b$.
If a new maximum is at least four, multiply once by its natural
unit. That entry drops by four and the other entries, previously
at most two, increase by at most one. Thus all maxima are at
most three. Denote the total unit multiplier by $V$, the resulting
columns by $B_j=VA_j$, and their maxima by $b_i''$.

Interpolate each $B_j$ on the six vertices. Every denominator
has degree four, so the coefficient of $X^5$ is zero.
Write $p$ for the largest $X$-degree among the reduced columns.
If $p\le1$, the translated element proves $n\in L_1$. Otherwise
$2\le p\le4$, and exchange gives $|J|=p$ with
$b_x''\ge w(x,J)$ for $x\notin J$. The cut is at least six.
For two vertices its weight is $8-2w_{ij}$, for four use
the complement, and for three it is twelve minus twice the
number of internal positive edges. Thus
\[
 b=6,\qquad b_i''=0\quad(i\in J),\qquad
 b_x''=w(x,J)\quad(x\notin J).
\]
Both sides meet at least two pairs, by the equality cases
of these counts. In particular $U_J$ has strictly negative
degrees on $J$ and strictly positive ones outside it.

Each $B_j$ now has the form $\alpha_j U_J+\gamma_j$ with
$\alpha_j,\gamma_j\in\C$. Indeed on $J$ and one outside
vertex, the interpolation terms for the $X^p$ coefficient all
have degree at most zero. Hence this coefficient $\alpha_j$
is constant. Subtract $\alpha_j U_J$ to leave degree $<p$,
with branch degrees at most zero on $J$. If the remaining
$X$-degree is $p'>0$, interpolate on $p'+1$ vertices of $J$
including two from different pairs. Each denominator has positive
degree, a contradiction. A scalar remainder must be constant
by the bounds on $J$.

Column independence ensures that the $B_j$ span $1,U_J$
over $\C$. For $p=2,4$ we have
\[
 n=6m+p\max_{\gamma_j\ne0}j+(6-p)\max_{\alpha_j\ne0}j,
\]
which is even. For $p=3$, multiplication back by $V^{-1}$
puts both $V^{-1}$ and $V^{-1}U_J$ in the original complex
column span. The former has $X$-degree at most two, while its
product with the monic cubic has degree three through five
with no reduction modulo $f$. This is impossible. The claim follows.

\paragraph{The endpoint for cubic substitution.}
For $n=6m+3$ and $m=5$ the claim suffices.
Indeed $b\le\lfloor(6m+3)/m\rfloor$. When $m=3$,
only $b=7$ remains. Then every $\rho_i=0$.
A nonzero positive column $G_1$ satisfies
$v_i(G_1)\le b_i'-1$ at every vertex, so $N_0(G_1)\le1$.
It must be a unit. Indeed after nonnegative translation,
positive $X$-degree would imply a cut of at least four by
exchange, and a nonconstant scalar has norm degree at least six.
After multiplying all columns by $G_1^{-1}$ their maxima are
at least one and still sum to seven. If their largest $X$-degree
is $p\ge2$, exchange gives a sum at least $p$ plus the cut of
a $p$-set. This is at least eight for $p=2,3,4$ and nine for
$p=5$. Thus the translated representative is binary, already
excluded. This settles the endpoint.
\end{proof}

Proposition~\ref{first} attains the upper bound except in degree
six, where Proposition~\ref{six} attains it. This completes the
proof of Theorem~\ref{main}.

\paragraph{AI use and verification.}
Earlier versions underwent AI-assisted mathematical review.
OpenAI Codex (GPT-6, desktop application, 29 December 2026)
checked proofs, compared related versions, assisted with
bibliographic verification and revised the English text. It
also developed additional checks of the finite computation,
including the second enumeration and the direct calculation for thirty vertices. The finite
verification in Section~\ref{sec:check} is part of the proof
of the upper bound. The extra checks do not replace it. The manuscript was primarily AI-generated; independent human verification is not claimed.

\appendix
\section{Recovering the finite verifier}\label{code}
The complete program is stored in comment lines of this single
\LaTeX{} file. Save the source as \texttt{extremal\_chains.tex}
and run the following as a Python script in the same directory.
It extracts the program without executing it.
\begin{verbatim}
from pathlib import Path
rows = Path("extremal_chains.tex").read_bytes().splitlines()
code = b"".join(row[2:] + b"\n" for row in rows if row.startswith(b"%|"))
Path("verify_extremum.py").write_bytes(code)
\end{verbatim}
The extracted file has SHA-256 digest
\begin{center}\small\ttfamily
c4ab1dd7b18e8e05e6d57ff6fee41ad6f7c56c0bac939a5f9646840ccbee0625
\end{center}
Run \texttt{python -B verify\_extremum.py} with CPython 3.10 or
later, with assertions enabled. The program requires no third-party
packages or data files. Compare the counts with Section~\ref{sec:check}.
An assertion checks that no case survives.
The separate reproducibility package also contains the final records
and optional independent tests of individual certificates.

\end{document}